\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\LL}{\mathcal L}
\newcommand{\norm}[2]{\|#1\|_{#2}}
\newcommand{\pn}[2]{\|#1\|_{P,#2}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\title[Identifying triggering from event times]{Identifying triggering from event times\\ with a reversible background}
\author{Chris Ozols}
\date{December 31, 2026}

\begin{document}
\begin{abstract}
Earthquakes can cluster because the background rate changes or because one shock sets off others. We ask whether the law of the times alone determines the share of the mean rate due to triggering. The answer is yes in the following model. On the real line, background events are Poisson given a jointly measurable nonnegative rate with constant finite positive mean almost everywhere. The joint laws of its integrals over bounded intervals are invariant under translations and time reversal. Each event independently produces Poisson offspring, recursively and independently of the background. In each model the triggering curve gives the offspring intensity per unit delay. It is bounded, measurable and nonnegative, vanishes at nonpositive delays, is continuous at positive delays and has integral below one. If two such models have the same timing law and at least one rate has a finite 256th moment at almost every time, the curves agree at every positive delay. Their integrals give the same triggered share, and all joint laws of background interval integrals agree. A finite third moment is enough if one of the curves has a convex logarithm at positive delays, as in exponential and modified Omori triggering. An eleventh moment is enough if one of the curves never increases at positive delays. If one curve is nonzero but tends to zero as the delay decreases to zero, stationarity suffices, without reversibility or any moment beyond the finite mean. All nine theorems have been proved in Lean~4. The question and proofs were found by AI systems, as described in Section~\ref{sec:end}.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A burst of earthquakes might record a change in strain on a fault. It might also be the family of a single shock. We ask how much of the mean event rate can be assigned to earlier events when the hidden background looks the same forward and backward in time. In the model below, two reversible backgrounds giving the same timing law must give the same share, triggering curve and background law if at least one rate has a finite 256th moment almost everywhere. For exponential and modified Omori triggering a finite third moment suffices. Neither rate needs to stay above a positive constant.

For exponential triggering, Hawkes~\cite[p.~86]{H} matched the mean and second-order properties with those of a doubly stochastic Poisson process. Petrillo~\cite[Theorem~1.1 and Proposition~2.1]{P} obtained equality in law. Exponential triggering on a constant positive background admits a Cox representation with a stationary random rate and no triggering. Thus we cannot simply drop time reversal.

For a constant background Bacry and Muzy~\cite[Theorem~1 and Corollary~1]{BM} recover it and the curve from first- and second-order statistics. Kresin, Tang, Baeumer and Wang~\cite{K} use third-order statistics to detect time direction in Poisson cluster processes. For constant immigration they separate many nonincreasing and heavy-tailed curves from every reversible process with an integrable reduced third factorial cumulant density~\cite[Proposition~4.3]{K}. Jung and Lee~\cite[Theorem~3]{J} prove generic local identification of normalized parameters in a model with Cox immigration and two or three event types. Here there is just one type, and both the curve and the background law are unknown in both models.

\subsection*{Model and data}
Time is $\R$, with its Borel sets and Lebesgue measure. On a probability space let $B(\omega,s)\ge0$ be jointly measurable, with $\E B(s)=\beta\in(0,\infty)$ for almost every $s$. Write $\ip Bf=\int B(s)f(s)\,ds$. The \emph{background law} consists of the joint distributions of
\[
 \left(\int_{(l_i,r_i]}B(s)\,ds\right)_{i=1}^j
\]
for all finite lists of bounded intervals, including empty, repeated and overlapping ones. We require stationarity, meaning invariance under every common translation. Reversibility means additional invariance under $(l_i,r_i]\mapsto(-r_i,-l_i]$. A \emph{curve} $h$ is measurable, bounded, nonnegative, zero on $(-\infty,0]$, continuous on $(0,\infty)$ and integrable with area $n_h=\int_0^\infty h(r)\,dr<1$.

We use the immigration and birth description of the linear Hawkes process~\cite{HO}, conditioning first on $B$. Immigrants are Poisson with rate $B(s)\,ds$. Every event has an independent Poisson process of children at delays of intensity $h(r)\,dr$, independently of immigration and of $B$. This applies in every generation. Generation $j$ has mean rate $\beta n_h^j$ by successive integration, starting at $j=0$. Thus the total mean rate is $\beta/(1-n_h)$, giving local finiteness and a fraction $n_h$ of the mean rate due to descendants.

A test $z$ is measurable, takes values in $[0,1]$ and equals one outside a bounded interval. Write
\[
 H_h f(x)=\int_0^\infty h(r)f(x+r)\,dr .
\]
We use the Hawkes--Oakes family equation and the generating functional
\begin{equation}\label{family}
 F(x)=z(x)\exp(H_h(F-1)(x)),\qquad
 \mathcal G_{B,h}(z)=\E\exp(-\ip B{1-F}).
\end{equation}
The equation holds at every $x$ for a measurable $[0,1]$-valued $F$. Here $F(x)$ is the expected product of $z$ over the family rooted at $x$, including the root factor $z(x)$. Averaging over its Poisson children gives the exponential by independence of their families. The family is finite almost surely since its expected size is $\sum_{j\ge0}n_h^j$. Applying the Poisson product formula again to the immigrants gives $\mathcal G$, the expected product over all events.

Equality of \emph{timing laws} means equality of the generating values in~\eqref{family} for every test and all corresponding solutions. Theorem~\ref{th:family} gives uniqueness and existence. This is equality in law of the unmarked event times. Indeed, taking products of functions constant on one interval and one elsewhere gives every joint count generating function. These determine the joint count laws by their power series, and interval counts determine the point process law.

\begin{theorem}\label{th:main}
Let $(B,h)$ and $(B',g)$ be two models as above, possibly on different probability spaces, with stationary reversible backgrounds and equal timing laws. Suppose
\[
 \E B(s)^{256}<\infty\ \text{for almost every }s
 \quad\text{or}\quad
 \E' B'(s)^{256}<\infty\ \text{for almost every }s .
\]
Then $h(t)=g(t)$ for every $t>0$, $n_h=n_g$, and the background laws agree.
\end{theorem}

Far fewer moments are enough for the curves used in practice. Call a curve \emph{log-convex} if it is positive with convex logarithm on $(0,\infty)$.

\begin{theorem}\label{th:regular}
Theorem~\ref{th:main} remains true if its moment condition is replaced by either of the following.
\begin{enumerate}
\item[(a)] At least one of the curves $h,g$ has bounded variation on $\R$, and at least one of the two rates has a finite eleventh moment at almost every time.
\item[(b)] At least one of the curves $h,g$ is log-convex, and at least one of the two rates has a finite third moment at almost every time.
\end{enumerate}
\end{theorem}

The exponential curve and the modified Omori curve of aftershock models~\cite{O} satisfy (b), and every curve that never increases at positive delays satisfies the condition on the curve in (a). This is Theorem~\ref{th:standard}. The other candidate curve need not belong to any such class.

\begin{theorem}\label{th:start}
Let $(B,h)$ and $(B',g)$ be two models with stationary backgrounds and equal timing laws. Suppose that $h(t)>0$ for some $t>0$ and
\[
 \liminf_{l\downarrow0}\frac1l\int_0^l h(r)\,dr=0 .
\]
Then $h(t)=g(t)$ for every $t>0$, $n_h=n_g$, and the background laws agree. Reversibility is not assumed.
\end{theorem}

The condition on the averages holds if $h(t)\to0$ as $t\downarrow0$, and in particular if triggering has a positive minimum delay. Curves are continuous at positive delays, so a curve that jumps up at its minimum delay is not covered.

\subsection*{Limits of the result}
The data are an exact law. We give no accuracy guarantee for a finite record and use no locations or magnitudes. Interval integrals cannot fix a rate at an exceptional time. Theorem~\ref{th:start} and Sections~\ref{sec:presence} and~\ref{sec:persistent} give answers with only first moments. We do not know whether the orders 256, 11 and 3 are needed. Does full identification hold for reversible backgrounds with only a finite mean and no extra assumption on background activity?

\subsection*{Plan of the proof}
We use large inputs on short intervals to show that any two candidate nonzero curves are proportional. If two scales remain, we compare two short intervals a distance $t$ apart. Each background gives a rule for reversing increments of a filtered rate. Alternating the two rules makes the odd moments through order eleven negligible on a suitable scale. The remaining identities contradict the nonnegativity of expectations of squares. Section~\ref{sec:shape} also recovers the background once the curves agree. Section~\ref{sec:two} gives the polynomial identities, Section~\ref{sec:reverse} controls the odd moments and Section~\ref{sec:even} gives the contradiction. For Theorem~\ref{th:regular} a short estimate for curves of bounded variation replaces the control of the odd moments in Section~\ref{sec:reverse}. It is given in Section~\ref{sec:regular}, together with the proof of Theorem~\ref{th:start}.

\section{Recovering the shape}\label{sec:shape}

\subsection*{Background integrals}
Tonelli gives $\E\ip B{|f|}=\beta\norm f1$ for $f\in L^1$. In particular almost every path is locally integrable, by taking the intervals $(-j,j]$, $j=1,2,\ldots$. The symmetries of the background law extend to finite lists of pairings with $L^1$ functions. Approximate them in $L^1$ by interval step functions and use the same bound to pass to the limit in probability. Interval endpoints do not affect any integral.

We will need rate variables at specified times. Put $Y_l(s)=l^{-1}\int_s^{s+l} B(x)\,dx$. On each bounded interval $I$,
\[
 \int_I\E|Y_l(s)-B(s)|\,ds\longrightarrow0\qquad(l\downarrow0).
\]
Indeed, average the corresponding translation errors for shifts in $[0,l]$. On each locally integrable path these errors tend to zero by $L^1$ translation continuity. For $l\le1$ they are bounded by twice the mass on $I+[-1,1]$. Now $\E|Y_l(s)-Y_b(s)|$ is independent of $s$. Integrating over $[0,1]$ proves that the averages converge in $L^1(\Prb)$, uniformly in $s$, to variables $X_s$. A subsequence with successive distances at most $2^{-j}$ gives a jointly measurable version by pointwise limits, set to zero where they fail. The integrated estimate gives $X_s=B(s)$ almost surely for almost every $s$.

Since $\E|Y_l(s+r)-Y_l(s)|\le 2\beta|r|/l$, $X_s$ is continuous in $L^1(\Prb)$. Left averages $Y_l(s-l)$ have the same limit by uniform convergence and continuity. Thus $X$ jointly with all the pairings inherits the background symmetries. If the $a$th moment is finite almost everywhere, $a\ge1$, choose a time of agreement with this property. Stationarity gives the same finite moment everywhere for $X$. Truncating at a fixed level and then using the common tail bound gives continuity in $L^a(\Prb)$. Write $\pn Ya$ for $(\E|Y|^a)^{1/a}$ and $\norm fa$ for a spatial norm. By Minkowski,
\begin{equation}\label{pair}
 \pn{\ip Bf}a\le\pn{X_0}a\norm f1 .
\end{equation}
In particular a nonnegative pulse of bounded mass shrinking to $s$ pairs with $B$ as its mass times $X_s$ up to $o(1)$ in $L^1(\Prb)$, by integrating $X_x-X_s$ against it.

\begin{theorem}\label{th:family}
For every curve $h$ and test $z$, equation~\eqref{family} has exactly one measurable $[0,1]$-valued family solution $F$, and $1-F$ is integrable.
\end{theorem}
\begin{proof}
This is a contraction argument for the standard equation~\cite{HO}. Write $H=H_h$, $n=n_h$, $Q=1-z$ and $V=1-F$. Then
\begin{equation}\label{deficit}
 V=1-(1-Q)e^{-HV}.
\end{equation}
The bounds of $H$ on $L^1$ and in the supremum norm are at most $n$ by integration. For $0\le Q\le1$ the right side preserves $[0,1]$ and contracts in supremum norm by $n$. Iterate from zero. Since $1-e^{-x}\le x$ for $x\ge0$, $V_{j+1}\le Q+HV_j$. Sum the geometric bound on the integrals and apply Fatou to get $\norm V1\le\norm Q1/(1-n)$.
\end{proof}

\subsection*{Large deficits}
For two curves fix $N=\max(n_h,n_g)<1$ and $M\ge1$ bounding both. In a single model omit the curve subscript. Assume equal timing laws. We need equality of
\[
 \mathcal T(Q)=\E e^{-\ip BV}
\]
for \emph{every} bounded integrable measurable $Q\ge0$, with $V$ the bounded nonnegative solution of~\eqref{deficit}. For $Q\le1$ this follows by truncation to bounded intervals. Indeed the integrated contraction gives $\norm{V-V'}1\le\norm{Q-Q'}1/(1-n)$ for two such inputs in one model. Use~\eqref{pair} and the Lipschitz bound one for $e^{-x}$ on $x\ge0$.

For general $Q$ put $C=4M/(1-N)$ and $A(x)=\exp(C\int_x^\infty Q)$. Then $1\le A\le e^{C\norm Q1}$, $HA\le nA$ and
\[
 H(QA)(x)\le M\int_x^\infty QA=M(A(x)-1)/C .
\]
The map in~\eqref{deficit} takes nonnegative inputs into $[0,1+Q]$. Its difference bound is $(1+Q)H|\Delta V|$. In the supremum norm with divisor $(1+Q)A$ the contraction factor is at most $\alpha=N+(1-N)/4$. Iteration again gives the integral bound, since $V_{j+1}=1-e^{-HV_j}+Qe^{-HV_j}\le HV_j+Q$. It preserves joint measurability in any parameters.

To continue the equality analytically, replace $Q$ by $wQ$ for complex $w$ near one. Start iteration at the real solution $V$. Write $\alpha'=N+(1-N)/2$ and take $r=\kappa A\le1/2$ with $\kappa>0$ so small that $e^{\alpha r}-1\le\alpha'r$ everywhere. If $|V'-V|\le rV$, then $\Re V'\ge0$ and
\[
 |H(V'-V)|\le rHV,\qquad |H(V'-V)|\le\alpha r
\]
by monotonicity of $A$ and $V\le1+Q$. At $b=HV$, the change in $1-e^{-b}$ is at most $e^{-b}(e^{rb}-1)\le r(1-e^{-b})$ by convexity. The change in $Qe^{-b}$ is at most
\[
 Qe^{-b}(e^{\alpha r}-1+|w-1|e^{\alpha r})\le rQe^{-b}
\]
if $|w-1|<\kappa(1-\alpha')/e$. Thus the bound $rV$ is preserved. With divisor $(1+2Q)A$ the map contracts there by $\alpha'$, since $e^{-z}$ is 1-Lipschitz on the closed right half-plane. Indeed $|w|<2$ and $H((1+2Q)A)\le\alpha'A$. The iterates are holomorphic pointwise and converge uniformly. For the spatial integrals use domination by $2V$ against the kernel or almost surely against $B$. For the final exponential use the bound one. These dominations preserve holomorphy by Fubini and Morera's theorem. Real uniqueness now gives analyticity of $\mathcal T(sQ)$ near $s=1$, hence near every $s>0$ by rescaling $Q$. Equality for small positive $s$ proves equality throughout.

\begin{theorem}\label{th:shape}
Let $(B,h)$ and $(B',g)$ be two models with stationary backgrounds and equal timing laws. If each curve is positive at some positive delay, there is a $p>0$ such that $g(t)=p h(t)$ for every $t>0$. Reversibility is not assumed.
\end{theorem}
\begin{proof}
For $l,u>0$ put $Q=1+u/l$ on $[0,l]$ and zero elsewhere. Denote the mass of $V$ on this interval by $A_h(l,u)$. Later values vanish by iteration, and earlier changes to $Q$ do not affect this mass. On the pulse $V=1+(u/l)e^{-HV}$, so
\begin{equation}\label{pulsebound}
 l+u e^{-M A_h(l,u)}\le A_h(l,u)\le l+u .
\end{equation}
Here $M$ can be replaced by any bound on $(0,l]$. As $l\downarrow0$ and $u\to\infty$, both masses diverge. Along any subsequence with $A_h/(A_h+A_g)\to c$, we show that
\begin{equation}\label{prop}
 c h(t)=(1-c)g(t)\qquad(t>0).
\end{equation}

Take a closed interval $J\subset(0,T)$ of positive length. In addition to the pulse put $Q=1$ on $[-T,0)$ except on $-J$, where $Q=1-y$. Call the solution $V_y$ for $0\le y\le1$. In one model write $A=A_h(l,u)$, let $h_-,h_+$ be the extrema on $J+[0,l]$, and set $Y=e^{h_- A}$. For $0\le y\le Y$ iterate from $D_0=0$ by
\[
 D_{j+1}=
 \begin{cases}
 y e^{-HV_0}e^{HD_j}&\text{on }-J,\\
 e^{-HV_0}(e^{HD_j}-1)&\text{before }-T,\\
 0&\text{elsewhere}.
 \end{cases}
\]
Then $0\le D_j\le V_0$. On $-J$ the unchanged pulse contributes at least $h_- A$ to $H(V_0-D_j)$, and before $-T$ use $V_0=1-e^{-HV_0}$. For $y\le1$ the iteration contracts by $n$ on this range and converges to $V_0-V_y$.

Each $D_j$ has a power series in $y$ with nonnegative coefficients on $[0,Y]$, by the exponential series and Tonelli. Pairings are finite almost surely by domination by $V_0$. The same series argument applies to
\[
 f_j(y)=\E\big[e^{-\ip B{V_0}}\exp(\ip B{D_j})\big]\le1 .
\]
Its coefficient of degree $b\ge1$ is at most $Y^{-b}$. For $j\ge1$ the coefficient of $y$ in $D_j$ is at least $e^{-n-h_+A}$ on $-J$, since the region before the pulse contributes at most $n$ there. Write $Z=\int_{-J} B$. Choose $a,\eta>0$ with $\Prb(Z\ge a)\ge\eta$ by the positive mean. We have $\E\ip B{V_0}\le\beta(T+A)/(1-n)$ by integrating $V_0\le HV_0$ before $-T$. For $A\ge1$ there is therefore probability at least $\eta/2$ that $Z\ge a$ and $\ip B{V_0}\le C_J A$, with $C_J=2\beta(T+1)/((1-n)\eta)$. Keeping the $b$th power in the exponential gives
\[
 \frac{\eta(a e^{-n})^b}{2b!}\,e^{-(b h_++C_J)A}
 \le [y^b] f_j(y)\le e^{-b h_-A}.
\]
These bounds pass to the generating value for $0\le y<1$. Indeed extract a subsequence converging in every coefficient, use the geometric majorant there, and use domination by $V_0$ for the pairings and by one for the exponentials. Uniqueness of power series makes the limiting coefficients common to the two models.

Compare the lower bound in the first model with the upper in the second. Take logarithms, divide by $b(A_h+A_g)$ and pass to the chosen limit. Continuity near $J$ gives
$c(\sup_J h+C_J/b)\ge(1-c)\inf_J g$. Interchange models as well. Let $b\to\infty$, then shrink $J$ to $t$. This proves~\eqref{prop}, even if a curve vanishes. When both curves are nonzero, $0<c<1$, as required.
\end{proof}

\subsection*{The value just after zero}
Suppose the curves differ. Relabel them as $h,ph$ with $h\ne0$ and $0\le p<1$, using Theorem~\ref{th:shape} when both are nonzero. Write $k=1,p$ for the models, $K=kh$, $H_k=H_{kh}$ and $n=n_h$. We show that $e_0=h(0+)$ exists and is positive.

For a mass $a\ge0$ at zero let
\begin{equation}\label{single}
 W_a=1-\exp(-H_k W_a-a K(-\cdot)),\qquad
 \Psi_k(a)=\E_k\exp(-aX_0-\ip B{W_a}).
\end{equation}
Iteration contracts by $kn$, gives $0\le W_a\le1$ and $\norm{W_a}1\le kna/(1-kn)$, and is increasing in $a$. Thus $\Psi_k$ is strictly decreasing since $\Prb_k(X_0>0)>0$.

Fix $v>0$ with $e^{-Mv}>p$. Along common widths $l\downarrow0$ take limits $c_k$ of $A_{kh}(l,v)$. By~\eqref{pulsebound}, $v e^{-Mv}\le c_k\le v$, so $c_1>p c_p$. Let $r$ be any limit of $h(t_j)$ for $t_j\downarrow0$. Choose a subsequence $l_j$ of the common widths below $t_j/2$ so that $|h(x)-h(t_j)|\le1/j$ for $|x-t_j|\le l_j$. For fixed $u>0$ use pulses $1+u/l_j$ and $1+v/l_j$ starting at $0,t_j$, with zero deficit elsewhere. Extract limits $a_k$ of the earlier masses. The later masses still tend to $c_k$. On the earlier pulse the later one contributes $kr c_k+o(1)$ uniformly to the field $H_k V$. The gap contributes at most $Mt_j$ and the pulse itself at most $M(l_j+u)$. Hence
\begin{equation}\label{cluster}
 u e^{-kr c_k-Mu}\le a_k\le u e^{-kr c_k},\qquad
 \Psi_1(c_1+a_1)=\Psi_p(c_p+a_p).
\end{equation}
For the equality, a pulse of mass $m_l\to m$ supported on $[s,s+l]$ contributes to the field with $L^1$ error from $mK(s-\cdot)$ at most
\[
 kn|m_l-m|+m_l\sup_{0\le b\le l}\norm{K(\cdot+b)-K}1 .
\]
This tends to zero, and here both locations tend to zero. The part of $V$ off the pulses, extended by zero on them, differs from $W_{c_k+a_k}$ in $L^1$ by at most $2l_j$ plus the forcing error plus $kn$ times that same distance. Absorb $kn$ and apply~\eqref{pair} and the pulse estimate for $X$.

If $r_1<r_2$ are two limits, choose $p c_p<c_*<c_1$. Use $u_2=u_1\exp((r_2-r_1)c_*)$. For sufficiently small $u_1>0$ we have $Mu_1<(r_2-r_1)(c_1-c_*)$ and $Mu_2<(r_2-r_1)(c_*-pc_p)$. Going from $(r_1,u_1)$ to $(r_2,u_2)$ strictly decreases $a_1$ and strictly increases $a_p$ by~\eqref{cluster}. Strict decrease of both $\Psi_k$ contradicts the equality. Boundedness now gives a right limit. If it were zero, take $u=j$ and $l_j<1/j$ with $h\le j^{-2}$ on $(0,l_j]$. Both masses divided by $j$ tend to one by~\eqref{pulsebound}. Then~\eqref{prop} gives $h=ph$, a contradiction.

Change time from $s$ to $x=e_0s$, replacing rates and curves by their values at $x/e_0$ divided by $e_0$. Substitution preserves areas, interval masses with rescaled endpoints, the symmetries, the moment condition and~\eqref{family} with rescaled tests. Thus we assume
\begin{equation}\label{scale}
 h(0+)=1,\qquad h(0)=0,\qquad q=1-p>0 .
\end{equation}
Enlarge $M$ as needed. The activity assumptions used later are also preserved by this change, by rescaling the interval or the lower bound and transporting each weight.

\subsection*{Recovering the background once the curves agree}
For the common operator $H$ and any bounded integrable $f\ge0$, put $y=\sum_{j\ge1}H^jf$. The series converges uniformly and in $L^1$. For small $a>0$ and $a<b<2a$ let $v=af+by$. Then $0\le v<1$ and $v-Hv=af+(b-a)Hf\ge0$. Hence $Q=1-(1-v)e^{Hv}$ satisfies $0\le Q\le v$ by $\log(1-v)\le-v$ and $Hv\ge0$. Its solution is $v$. Thus $\E e^{-a\ip Bf-b\ip By}$ agrees in the two models. For fixed $a$ continue in $b>0$ by analyticity of the Laplace transform (use domination by one in the right half-plane), then let $b\downarrow0$. Continue in $a$ to all $a>0$. Taking $f$ to be sums of interval indicators with nonnegative integer coefficients gives all joint moments of the exponentials of the negative masses. Polynomials are dense on the compact cube by Stone--Weierstrass. The laws there agree, and applying $-\log$ recovers the finite masses almost surely.

\section{Two short intervals}\label{sec:two}

Assume the hypotheses of Theorem~\ref{th:main} and, toward a contradiction, distinct curves as in~\eqref{scale}. We turn the timing law into identities for polynomials. In the rest of the main proof, limits of pulses are taken at fixed separation $t>0$ before $t$ tends to zero.

\subsection*{The response to a pulse}
For $k\ge0$ put $w_k(u)=k^{-1}\log(1+ku)$ if $k>0$, and $w_0(u)=u$. Take a bounded integrable $f\ge0$, $u,v,y\ge0$, $yf\le1$. Use deficit $yf$ except on $[0,l]$ and $[t,t+l]$, $l<t$, where it is $1+u/l$ and $1+v/l$. We claim that $\E_k e^{-Z}$ agrees for the two models, where
\begin{equation}\label{two}
\begin{aligned}
 W&=1-(1-yf)e^{-b}, & b(x)&=H_kW(x)+aK(-x)+cK(t-x),\\
 c&=w_k(v e^{-b(t)}), & a&=w_k(u e^{-b(0)}),\\
 Z&=aX_0+cX_t+\ip BW .
\end{aligned}
\end{equation}
Here $a,c$ are limiting pulse masses. To see this, extract convergent masses, bounded by $l+u,l+v$. For these limits the regular equation for $W$ contracts by $kn$ and $W\le yf+b$ gives integrability by iteration. The same forcing estimate as in the proof of~\eqref{cluster} gives $L^1$ convergence of the part off the pulses to $W$. Its convolution thus converges uniformly to $H_kW$, continuous by translation continuity of $K$ in $L^1$. The field from outside each pulse therefore tends uniformly there to $b(0)$ or $b(t)$, using continuity at delay $t$ and $K(0)=0$.

On a pulse ending at $x_*$ with parameter $d$, put $L_l(s)=l V(x_*-ls)$, $0\le s\le1$. With external field $b_l\to b_*$ uniformly,
\[
 L_l(s)=l+d\exp\left(-b_l(s)-\int_0^s K(l(s-r))L_l(r)\,dr\right).
\]
The limit is $L(s)=d'/(1+kd's)$, $d'=d e^{-b_*}$, by substitution. Indeed $L_l\le l+d$, and $K(0+)=k$ bounds the absolute difference by $o(1)+dM\int_0^s|L_l-L|$ uniformly, ignoring the null diagonal. Iteration multiplies the uniform error by at most $e^{dM}$ since the $j$th iterated integral of one is $s^j/j!$. The mass tends to $\int_0^1L=w_k(d')$. This proves the mass equations. They have unique values by solving from the future, first on $[t,\infty)$, then for $c$, on $[0,t)$, for $a$, and finally before zero. Each regular equation contracts by $kn$. Pairing with $B$ as in~\eqref{cluster} proves the claim.

\subsection*{Smoothing the rate}
Let $T$ be past convolution by $h$, so $Tf(x)=\int h(r)f(x-r)\,dr$. Put
\[
 A_k=I-kT,\qquad A_k^{-1}=I+R_k,\qquad
 R_k=\sum_{j\ge1}(kh)^{*j},\qquad \mu_k=A_k^{-1}X .
\]
We use a density also for its past convolution operator, and a bar for reflection of a density or filter. Thus $\bar R_k$ acts toward the future. The density $R_k$ has integral $kn/(1-kn)$ and supremum at most $kM/(1-kn)$ by the geometric series. All terms after the first are continuous by $L^1$ translation continuity against a bounded factor, and the series converges uniformly. It vanishes at nonpositive delays, is continuous at positive delays and has right limit $k$ at zero. From $R_k=kh+kh*R_k$ we have
\begin{equation}\label{res}
 R_k(t)=k h(t)+k^2 t+o(t)\qquad(t\downarrow0),
\end{equation}
since both factors in the convolution approach $k$ uniformly on $(0,t)$. The process $\mu_k$ is stationary, has mean $\lambda_k=\beta_k/(1-kn)$ and is continuous in every available $L^a(\Prb)$ by integrating increments of $X$ against $R_k$ and using Minkowski. Here $\beta_k$ is the mean in model $k$.

Set $\phi(b)=b-1+e^{-b}$ and $\rho=yf e^{-b}-\phi(b)$. Then $W=b+\rho$. Invert $I-H_k$ in~\eqref{two} and use Fubini to obtain
\begin{equation}\label{source}
 \begin{aligned}
 b(x)&=aR_k(-x)+cR_k(t-x)+\bar R_k\rho(x),\\
 Z&=a\mu_k(0)+c\mu_k(t)+\ip{\mu_k}\rho .
 \end{aligned}
\end{equation}
Indeed $(I-H_k)^{-1}K(s-\cdot)=R_k(s-\cdot)$ and $\ip B{(I-H_k)^{-1}\rho}=\ip{\mu_k}\rho$. Absolute integrability in mean follows from~\eqref{pair}.

\subsection*{Coefficients and the one-sided moment assumption}
Write $r=256$. In a model with the stated moment, compute through total degree $r$ in $u,v,y$ using~\eqref{two} and~\eqref{source}, with zero constant terms for $a,c,b,\rho,Z$. At each degree first compute $\rho$, then $c,a$, then $b,Z$. Only lower degrees of $b$ enter the first three calculations, since $\phi$ starts in degree two and each mass has an input factor. Use the usual exponential series and $[u^j]w_k=(-1)^{j-1}k^{j-1}/j$ for $j\ge1$, with $0^0=1$. The spatial coefficients are bounded and integrable by induction.

These are actual expansions on rays of nonnegative inputs scaled by $\theta\downarrow0$. Indeed $a\le\theta u$, $c\le\theta v$, and $W$ is bounded by $\theta$ times
\[
 (I-H_k)^{-1}(yf+uK(-\cdot)+vK(t-\cdot)).
\]
This follows by iteration of $W\le\theta yf+b$. Thus $b=O(\theta)$ in both $L^1$ and supremum norm. If the expansion of $b$ through degree $j-1$ has error $O(\theta^j)$ in both, substitution in $\rho$ costs $O(\theta^{j+1})$ since its derivative in $b$ is $O(\theta)$ there. Scalar Taylor remainders have the same bounds by $\norm{b^i}1\le\norm b\infty^{i-1}\norm b1$. The factor $\theta$ in each mass gives the same error there, using the uniform bound at the evaluation points. Equation~\eqref{source} closes the induction. It gives error $O(\theta^{r+1})$ for $Z$ in $L^r(\Prb)$ by~\eqref{pair}. Also $0\le Z\le\theta Y$ for one $Y$ of finite $r$th moment by the displayed majorant. The order-$r$ exponential remainder is bounded by $C_r Z^r\min(1,Z)$ for $Z\ge0$ by Taylor's formula below one and polynomial growth above one. Dominated convergence and H\"older therefore justify termwise expectation through degree $r$ with error $o(\theta^r)$.

For a single pulse with no regular input this gives an expansion of $\Psi_k(w_k(u))$. By equality it holds in the other model too. Compose there with the analytic inverse of $w_k$, namely $(e^{ka}-1)/k$ or $a$ at $k=0$. Thus the other $\Psi_k(a)$ has an expansion through order $r$ with remainder $o(a^r)$ before we have established the rate moment in that model.

In that model, for $0\le z\le a$ the difference $W_a-W_{a-z}$ from~\eqref{single} has nonnegative forward differences of all orders. Indeed iterate from zero the map
\[
 D\longmapsto e^{-H_k W_a-aK(-\cdot)}
     \big(\exp(H_kD+zK(-\cdot))-1\big).
\]
The iterates lie between zero and $W_a$ and contract by $kn$ there. They have nonnegative power series coefficients in $z$ by Tonelli, as do the exponentials of their pairings with $B$. Thus both have nonnegative forward differences by the binomial formula. This passes to the limits by domination of the pairings by $\ip B{W_a}$. Set $\sigma=a/r$. The $r$th forward difference at zero with step $\sigma$ of $\Psi_k(a-z)$ is $O(a^r)$ since it kills lower degrees. It is at least
\[
 \E_k\left[e^{-aX_0-\ip B{W_a}}(e^{\sigma X_0}-1)^r\right].
\]
Indeed, factor out the weight at $a$ and apply the differences to $e^{zX_0}e^{\ip B{W_a-W_{a-z}}}$. In $\Delta(fg)=(\Delta f)g(\cdot+\sigma)+f\Delta g$ keep the term always differencing the first factor. The second is at least one. The original weighted integrands are bounded by one. Divide by $\sigma^r$ and use $e^x-1\ge x$. As $a\downarrow0$ the past pairing decreases to zero almost surely by its mean bound in~\eqref{single}. Fatou proves $\E_k X_0^r<\infty$.

We may now equate coefficients of $\E_k e^{-Z}$ through degree $r$ in both models. Equality on each positive ray identifies the homogeneous terms successively. These are polynomials in the directions, so equality extends to signed $u,v,y$ and signed bounded integrable $f$ by first giving its positive and negative parts separate parameters. All subsequent signed substitutions concern only finite polynomials.

\subsection*{The size of an increment}
The coefficient of $u$ in $Z$ is $\mu_k(0)$ by~\eqref{source}, so the linear comparison gives $\lambda_1=\lambda_p=\lambda>0$. Set $y=0$. In the coefficient of $uv$, $c$ contributes zero, $a$ contributes $-R_k(t)$ and $\rho$ contributes $-R_k(-x)R_k(t-x)$ by~\eqref{source}. Including the cross term from $Z^2/2$ in the exponential, we see that the quantities
\begin{equation}\label{second}
 C_k(t)+\lambda(R_k(t)+J_k(t)),\qquad
 C_k(t)=\E_k\mu_k(0)\mu_k(t),\quad J_k(t)=\int R_k(x)R_k(x+t)\,dx
\end{equation}
agree. Write $D(s)=\mu_k(s+t)-\mu_k(s)$ in model $k$, and suppress evaluation at $s=0$. Put $\Delta f(x)=f(x+t)-f(x)$ and
\begin{equation}\label{size}
 I_k=\int_0^\infty(\Delta R_k)^2,\qquad
 S=t+\sum_{k=1,p}(\E_kD^2+I_k),\qquad \delta=S^{1/160}.
\end{equation}
Then $S\to0$ by $L^2$ continuity. On the whole line $\norm{\Delta R_k}2^2=I_k+O(t)$, including the crossing of zero. Subtract~\eqref{second} from its right limit at zero. The drops of $C_k,J_k$ equal $\E_kD^2/2,\norm{\Delta R_k}2^2/2$, respectively. Hence $R_1(t)-R_p(t)=q+O(S)$, and~\eqref{res} gives
\begin{equation}\label{drop}
 d=1-h(t)=O(S),\qquad R_k(t)=k+O(S).
\end{equation}

We will use $\norm{\Delta h}2=O(\sqrt S)$ and $\sup_{x>0}|\Delta R_k(x)|=O(\sqrt S)$. The first follows from $h=R_1-h*R_1$ by putting the increment on $R_1$ in the convolution. For the second let $F=R_1-R_p$. By~\eqref{second}, $\sup_{x>0}|\Delta F(x)|=O(\sqrt S)$, since the increments of $C_k,J_k$ are bounded by $\pn{\mu_k(0)}2\pn D2$ and $\norm{R_k}2\norm{\Delta R_k}2$. Since $R_1-R_p=A_1^{-1}(A_p-A_1)A_p^{-1}$ as operators, multiplying out gives
\[
 qR_1=F-ph*F,\qquad qR_p=p(F-h*F).
\]
Now use $\norm{h*\Delta F}\infty\le\norm h2\norm{\Delta F}2$. The restriction to $x>0$ in the supremum leaves the jump at zero intact.

\section{Alternating the two reversals}\label{sec:reverse}

\subsection*{Filters}
A filter $P=aI+f$ acts by $PY(s)=aY(s)+\int f(r)Y(s-r)\,dr$ with a real $L^1$ density $f$. Such filters commute by Fubini. Their norm on spatial $L^2$ or on stationary variables in $L^b(\Prb)$, $b\ge1$, is at most $|a|+\norm f1$ by Minkowski. Reflection replaces $f(x)$ by $f(-x)$. Set
\[
 L_k=A_k\bar A_k^{-1},\qquad U=L_pL_1^{-1}.
\]
Each has reflection equal to its inverse, hence is an isometry in both $L^2$ norms. Indeed moving a filter to the other factor in an inner product reflects it, by translation invariance in space or joint stationarity in probability, with Fubini justified by Cauchy--Schwarz. All these integrals at fixed times exist almost surely by the norm bound. Joint laws of the filtered variables used below follow from those of $X$ and its pairings, since compositions reduce to a scalar and an integrable density.

Write $\tau_x Y(s)=Y(s-x)$. Reflecting the background about $t/2$ gives the joint rule in model $k$
\begin{equation}\label{turn}
 \tau_x PD\ \longmapsto\ -\tau_{-x} L_k\bar P D .
\end{equation}
Indeed the endpoints interchange, and the filter $PA_k^{-1}$ acting on $X$ becomes $\bar P\bar A_k^{-1}$. Use $X=A_k\mu_k$. Two successive rules, first $1$ then $p$, multiply each input filter by $U$. To use them together we need to compare certain products between the models.

With $\delta$ as in~\eqref{size}, put $m=\lceil\delta^{-3}\rceil$. Call $U^iD$ and $U^iL_1D$ for $|i|\le8m$ the basic variables. A difference will mean a translated difference of two basic variables, or a finite linear combination of these with bounded sum of absolute coefficients. All estimates below are uniform in translations and indices and for any fixed such coefficient bound. We also use $G$ for combinations of untranslated basic variables with bounded absolute coefficient sum and coefficient sum one. Then $G-D$ is a difference.

Each difference $V$ has an exact representation, common to both models,
\begin{equation}\label{test}
 V=\ip{\mu_k}g,\qquad \norm g2=O(m\sqrt S)=O(\delta^{77}),
\end{equation}
where $g$ is bounded and integrable for each $t$. Indeed $U,U^{-1},L_1$ are $I$ plus bounded integrable densities with $L^2$ increments $O(\sqrt S)$. Expand their factors $I-kT,I+R_k$ and reflections, putting the increment on one density and using the $L^1$ bounds on the rest. In a product $P_1\cdots P_j$ subtract $I$ by summing $P_1\cdots P_{i-1}(P_i-I)$. Each prefix is an isometry and commutes with increments. Thus the density of a difference of basic filters has $L^2$ increment $O(m\sqrt S)$. For density $f$ its action on $D$ uses $g(x)=f(t-x)-f(-x)$. Translate this test and add as required. We use no uniform bound on $\norm g1$ or $\norm g\infty$.

\subsection*{Mixed coefficients}
In~\eqref{two} put $u=-z,v=z$ and keep the regular input $yf$. Estimates for series refer to individual coefficients through total degree $r=256$. Write $O_b$ for a bound in $L^b(\Prb)$. First assume only $\norm f2\le C$ in addition to boundedness and integrability. The coefficients of $a,c$ are bounded. Those of $b$ are bounded in spatial $L^2$ and supremum norm. The coefficients of $\rho$ are bounded in $L^2$, and also in $L^1$ except for $yf$. For positive $z$-degree we have
\begin{equation}\label{mixed}
 \norm b2=O(\sqrt S),\qquad
 \norm\rho1+|a+c|=\begin{cases} O(S)&\text{in pure }z\text{ terms},\\
 O(\sqrt S)&\text{otherwise}.\end{cases}
\end{equation}

Here are the induction details. At degree one $\rho=yf$, $c=z$, $a=-z$. In higher degrees each term of $\rho$ contains $f$ and at least one earlier field $b$, or at least two earlier fields. Use one $L^2$ factor and uniform bounds on the remaining fields for $L^2$, and two $L^2$ factors for $L^1$, always using $f$ in $L^2$ when present. A term involving $z$ has a field of positive $z$-degree. Pair it with another $L^2$ factor for the gain $\sqrt S$ in $L^1$, or pair two such fields for the gain $S$ in pure $z$ terms.

By future support, all positive $z$-degree fields vanish on $[t,\infty)$ inductively, so $b(t)$ depends only on $y$. We have $b(t)=\bar R_k\rho(t)$, bounded coefficientwise by $\norm{R_k}2\norm\rho2$, and $c=w_k(z e^{-b(t)})$. Also
\[
 b(0)-b(t)-kc=(R_k(t)-k)c+\bar R_k\rho(0)-\bar R_k\rho(t).
\]
The right side is $O(\sqrt S)$ by~\eqref{drop} and Cauchy--Schwarz on $\int(R_k(x)-R_k(x-t))\rho(x)\,dx$, and $O(S)$ for pure $z$ by the $L^1$ estimate on $\rho$ and boundedness of $R_k$. If the left side vanished, $a$ would equal $-c$, since $w_k(-z e^{-b(t)-kc})=-c$ by $e^{kc}=1+kz e^{-b(t)}$, also directly for $k=0$. Subtraction in the finite polynomials gives the asserted bounds on $a+c$. Only earlier field degrees enter the masses. Finally write
\begin{equation}\label{field}
 b(x)=c\,\Delta R_k(-x)+(a+c)R_k(-x)+\bar R_k\rho(x).
\end{equation}
For $z$-dependent coefficients the last term has both norms $O(\sqrt S)$ by $\norm\rho1$ and the two norms of $R_k$. For the others use $\norm\rho2$ and the $L^1,L^2$ bounds on $R_k$. The first term has bounded supremum and $L^2$ norm $O(\sqrt S)$. This proves the induction.

Now use $f=\delta^{-77}g$ from~\eqref{test}, then replace $y$ by $\delta^{77}y$. Since $Z=cD+(a+c)\mu_k(0)+\ip{\mu_k}\rho$, we obtain
\[
 Z=w_k(z)D+yV+E,\qquad E_{ij}=[z^iy^j]E ,
\]
with $E_{01}=0$ and the following bounds.
\begin{equation}\label{errors}
 \begin{array}{c|cc}
 &\pn{E_{ij}}r&\pn{E_{ij}}2\\ \hline
 i>0,\ j=0&O(\delta^{160})&O(\delta^{160})\\
 i=0,\ j\ge2&O(\delta^{77j})&O(\delta^{77j})\\
 i>0,\ j\ge1&O(\delta^{77j})&O(\delta^{80+77j})
 \end{array}
\end{equation}
Indeed $c=w_k(z)$ at $y=0$, $\pn Dr=O(1)$ and $\pn D2\le\delta^{80}$. Every $y^j$ brings a factor $\delta^{77j}$. At positive $z$-degree the remainder after $cD$ has the additional factor $\sqrt S=\delta^{80}$ by~\eqref{mixed} and~\eqref{pair}, or $S$ when $j=0$. At zero $z$-degree the only term requiring special treatment is exactly $yV$.

\subsection*{Uniform high moments}
Write $\mathcal D=\E_p-\E_1$ on expressions interpreted in their respective models. Let $M_0\ge1$ be the maximum of one and both models' norms $\pn{U^iD}r$ in the band $|i|\le8m$. It is finite for fixed $t$. Since $L_1$ is fixed and commutes with $U$, all basic variables and differences have norms $O(M_0)$. Compare coefficients of $y^r$ and $zy^{r-1}$ in $\E_k e^{-Z}$. Dropping $E$ costs $O(\delta^{77}M_0^{r-1})$ by H\"older, since every changed product has at least one error and at most $r$ factors. Only the linear term of $w_k$ enters. Thus
\begin{equation}\label{high}
 |\mathcal D V^r|+|\mathcal D(DV^{r-1})|\le C\delta^{77} M_0^{r-1}.
\end{equation}
Here and below we polarize a power by the identity
\[
 j!\prod_{i=1}^j V_i=\sum_{A\subseteq\{1,\ldots,j\}}(-1)^{j-|A|}
                  \left(\sum_{i\in A}V_i\right)^j .
\]
In particular $D$ in the second bound can be replaced by any untranslated basic variable by adding a difference.

In a model-1 expectation of this last form, multiplying all input filters by $U$ costs $O(\delta^{77}M_0^{r-1})$. Indeed apply~\eqref{turn} in model 1, change model by~\eqref{high}, apply~\eqref{turn} in model $p$ and change back. The two minus signs cancel on each input and $L_p\bar L_1=U$. The first reflection swaps the two basic families and negates their indices, apart from signs. Thus only starting and ending indices must be in range. A backward step follows by reversing the comparison.

For $|j|\le8m$ set $V=(U^j-I)D$. Shift all inputs in $\E_1(U^jD)V^{r-1}$ back $j$ steps. The endpoint is $\E_1 D[(I-U^{-j})D]^{r-1}$ and all intermediate indices stay in the band. Both the endpoint and $\E_1 DV^{r-1}$ are $O(M_0^{r-1})$ by H\"older. Subtract the latter and transfer by~\eqref{high} to get
\[
 \E_k|V|^r\le C(1+m\delta^{77})M_0^{r-1}
\]
since $r$ is even. Now $U^jD=D+V$ gives $M_0^r\le C'(1+m\delta^{77})M_0^{r-1}$. Division bounds $M_0$ uniformly. Thus every basic variable has bounded $L^r(\Prb)$ norm, and its $L^2$ norm is at most $\delta^{80}$ by isometry.

\subsection*{The quadratic and cubic comparisons}
For $j\ge2$ and $3\le i+j\le5$, dropping $E$ in $[z^iy^j]\E_k e^{-Z}$ costs $O(\delta^{220})$. To check products of errors too, note that for $d'\le r$ factors with uniformly bounded $r$th moments, on $\max |Y_i|>\delta^{-1}$,
\begin{equation}\label{tail}
 \prod_{i=1}^{d'}|Y_i|\le\delta^{r-d'}\sum_{i=1}^{d'} |Y_i|^r .
\end{equation}
This follows by using the largest factor. A term consisting of just one error at the desired bidegree costs $O(\delta^{231})$ by~\eqref{errors}, since $77\cdot3=231$ and $80+77\cdot2=234$. In each changed product of two or more factors take one error in $L^2$ at cost $O(\delta^{154})$ and any other factor in $L^2$ at cost $O(\delta^{80})$. Cut the remaining at most three at $\delta^{-1}$ and use Cauchy--Schwarz. The cost is $O(\delta^{154+80-3})$ plus a tail of order $O(\delta^{251})$ by~\eqref{tail}.

Extract $y^j$ and polarize. For a product $F$ of $j$ differences the coefficients
\[
 [z^i]\E_k F e^{-w_k(z)D}
\]
agree to $O(\delta^{220})$ in these ranges. In particular we can change model with this error on three to five differences, or on one untranslated basic variable and two or three differences, by writing that variable as $D$ plus a difference. As for~\eqref{high}, a simultaneous shift by $U$ in model 1 therefore costs $O(\delta^{220})$ on those products. This applies by linearity to the bounded combinations defining $G$. In these shifts $U$ acts on every linear input separately, never on the product.

Substitute $z=w_p^{-1}(s)$. Then $w_p(z)=s$ and
$w_1(z)=s-qs^2/2+q(2-p)s^3/6+O(s^4)$, also for $p=0$. Insert $e^{-s(G-D)}$ in each expectation by expanding it, using each extra factor $G-D$ as one more difference. To extract degree $b=2$ for $j=2,3$ or $b=3$ for $j=2$, the term with $(G-D)^a$ needs $j+a$ differences and degree $b-a$ in $s$. If $b=a$ there are at least three differences. Otherwise only positive degrees $i\le b-a$ in $z$ enter. Thus all comparisons used lie in the proved ranges. In model 1 the exponential becomes
$e^{-sG}(1+qs^2D/2-q(2-p)s^3D/6)$ through degree three. We obtain
\begin{equation}\label{compare}
 \begin{aligned}
 \mathcal D(G^2 F)&=q\E_1 DF+O(\delta^{220}) &&(j=2,3),\\
 \mathcal D(G^3 F)&=3q\E_1 GDF+q(2-p)\E_1 DF+O(\delta^{220}) &&(j=2).
 \end{aligned}
\end{equation}

\subsection*{Averaging over the shifts}
We show that in either model
\begin{equation}\label{fourth}
 \E_k |(I-L_1)D|^4=O(\delta^{213}).
\end{equation}
The isometry argument controls second moments. To control a fourth moment we shift the average and the squared difference together. Take
\[
 V=(I-L_1)D,\quad C=(I+L_1)D/2,\quad
 w_i=e^{-\delta^2|i|}\ind_{\{|i|\le m\}},\quad W=\sum_{i\in\mathbb Z}w_i ,
\]
\[
 G=W^{-1}\sum_i w_i U^i C,\qquad
 G_i=U^iG,\qquad F_{i,x}=(\tau_x U^i V)^2 .
\]
All sums with unspecified limits are over the integers. Indices needed below have absolute value at most $2m+2$. An adjacent change of weight costs at most $2\delta^2 w_i$ except for an additional $e^{-\delta^2 m}$ at either boundary. This follows from $e^{\delta^2}-1\le2\delta^2$ for small $\delta$. Boundary costs against bounded expectations are $O(\delta^{300})$ since $\delta^2m\ge\delta^{-1}$.

Write
\[
 a_{i,x}=\E_1G_i^2F_{i,x},\quad b_{i,x}=\E_pG_i^2F_{i,x},\quad
 d_{i,x}=\E_1 DF_{i,x}.
\]
Let $A_x=\sum w_i a_{i,x}$, $B_x=\sum w_i b_{i,x}$, $A=\sup_x A_x$, $B_*=\sup_x B_x$. These are nonnegative and finite by the uniform moments. Under~\eqref{turn} in model 1, $C$ changes sign and $V$ stays fixed. In model $p$ there is an additional shift by $U$. Since $\bar U=U^{-1}$ and the weights are symmetric, the pair $(G_i,F_{i,x})$ becomes $(-G_{-i},F_{-i,-x})$ or $(-G_{1-i},F_{1-i,-x})$, respectively. Hence
\[
 a_{i,x}=a_{-i,-x},\qquad b_{i,x}=b_{1-i,-x}.
\]
Subtract the quadratic comparison~\eqref{compare} at $(1-i,-x)$ from that at $(i,x)$. The left side becomes $a_{i-1,x}-a_{i,x}$. Reflect the second $d$ in model 1 and shift all its inputs once to get
\[
 d_{1-i,-x}=-\E_1 (L_1D)F_{i-1,x}
           =-\E_1 (L_pD)F_{i,x}+O(\delta^{220}).
\]
Thus $q\E_1((I+L_p)D)F_{i,x}=a_{i-1,x}-a_{i,x}+O(\delta^{220})$.
Sum with weights. Reindexing costs at most $2\delta^2 A_x+O(\delta^{300})$, and the summed error is $O(\delta^{217})$. By stationarity the same estimate with $A$ holds when $((I+L_p)D)$ is translated by $y$, since this replaces $x$ by $x-y$. Now
\[
 (I+L_p)^{-1}=\bar A_p(A_p+\bar A_p)^{-1},
 \qquad A_p+\bar A_p=2(I-p(T+\bar T)/2).
\]
The inverse is a scalar plus an $L^1$ density by the geometric series, since $pn<1$. Integrate the translated bounds against this fixed filter, using Fubini by the uniform product bounds. Divide by $q>0$ and use~\eqref{compare} once more to obtain
\begin{equation}\label{sumd}
 \left|\sum_i w_i d_{i,x}\right|\le C_0\delta^2 A+O(\delta^{217}),\qquad
 B_*\le (1+C_1\delta^2)A+O(\delta^{217}).
\end{equation}

Let $H_x=\sum w_i\E_1[G_i D F_{i,x}]$. In $H_x-A_x$ the inputs are $G_i$, the difference $D-G_i$ and two more differences. Shift them all back $i$ steps. This costs $O(m^2\delta^{220})=O(\delta^{214})$ in the sum. Hence
\[
 H_x-A_x=\E_1 G\left(\sum_i w_i U^{-i}D-WG\right) F_{0,x}
              +O(\delta^{214}).
\]
The bracket equals $\tfrac12\sum_i w_i U^i V$ by symmetry. Model-1 reflection preserves the bracket, negates $G$ and changes $x$ to $-x$. Since $A_x=A_{-x}$, we get
\begin{equation}\label{sumh}
 H_x+H_{-x}=2A_x+O(\delta^{214}).
\end{equation}

Finally let $T_{k,x}=\sum w_i\E_k G_i^3 F_{i,x}$. Reflection gives $T_{1,x}+T_{1,-x}=0$. In model $p$ the corresponding sum has weights $w_i-w_{1-i}$ after reindexing. Use $|G_i|^3\le\delta^{-1}G_i^2$ when $|G_i|\le\delta^{-1}$ and~\eqref{tail} otherwise. The weight bound and at most $2m+3$ terms yield
\[
 |T_{p,x}+T_{p,-x}|\le C_2\delta B_*+O(\delta^{248}).
\]
Sum the cubic comparison at $x,-x$ with the weights. By~\eqref{sumd} and~\eqref{sumh},
\[
 6q A_x\le C_2\delta B_*+C_3\delta^2 A+O(\delta^{214}).
\]
Take the supremum and insert~\eqref{sumd}. The coefficient of $A$ on the right tends to zero, while $q>0$ is fixed. Absorption gives $A+B_*=O(\delta^{214})$.

At $i=x=0$ the weight is one, so $\E_k G^2V^2=O(\delta^{214})$. Apply the quadratic comparison to $F=V^3$. Cutting $|V|$ at $\delta^{-1}$ and using~\eqref{tail} gives $\mathcal D(G^2 V^3)=O(\delta^{213})$. But $\E_1 DV^3=\E_1(C+V/2)V^3=\E_1 V^4/2$ by reflection. This proves~\eqref{fourth} for model 1, and the four-difference comparison transfers it to model $p$.

\subsection*{Odd moments}
The identity $I-L_p=p\bar A_1\bar A_p^{-1}(I-L_1)$ follows by multiplication. The fixed filter is bounded in $L^4(\Prb)$, so for $Y=L_kD$ we have $\E_k|D-Y|^4=O(\delta^{213})$. For odd $3\le j\le11$, reflection gives $\E_k D^j=-\E_k Y^j$. On $\max(|D|,|Y|)\le\delta^{-1}$ and $|D-Y|\le\delta^9$,
\[
 |D^j-Y^j|\le j|D-Y|\max(|D|,|Y|)^{j-1}
 \le 11\delta(D^2+Y^2).
\]
This costs $O(\delta^{161})$ in expectation. On the same cutoff with $|D-Y|>\delta^9$ use $|D-Y|\le\delta^{-27}|D-Y|^4$ and $\max(|D|,|Y|)^{j-1}\le\delta^{-10}$, at cost $O(\delta^{176})$. The tail is $O(\delta^{245})$ by bounding the larger absolute value to power $j$ by $\delta^{256-j}$ times its 256th power there. Consequently
\begin{equation}\label{odd}
 \E_k D^j=o(S)\qquad(j=3,5,7,9,11).
\end{equation}

\section{The even moments are incompatible}\label{sec:even}

\subsection*{The contribution between the pulses}
Use $u=-z,v=z,y=0$ through degree eleven. We have $c=w=w_k(z)$, $b(t)=0$, $\rho=-\phi(b)$, $a+c=O(S)$ and $\norm\rho1=O(S)$ by~\eqref{mixed}. All fields vanish after $t$. On $0<x<t$,
$b(x)=wR_k(t-x)+\bar R_k\rho(x)=kw+o(1)$ uniformly. Hence
\[
 b(0)-kw=(R_k(t)-k)w-\int_0^t R_k(x)\phi(b(x))\,dx
        =-kdw+k^2tw-kt\phi(kw)+o(t)
\]
by~\eqref{res}. This is $O(S)$ by~\eqref{drop}. As a function of $b$, $w_k(-z e^{-b})$ has value $-w$ and derivative $z$ at $b=kw$, since $e^{-kw}=1/(1+kz)$. This holds also at $k=0$. Terms quadratic in the displacement are $O(S^2)$ coefficientwise. Thus
\[
 a+c=z(-kdw+k^2tw-kt\phi(kw))+o(S).
\]
Using $\phi(kw)=kw-kz/(1+kz)$ gives
\begin{equation}\label{gap}
 a+c+\int_0^t\rho(x)\,dx=kt(z-w)-kdzw+o(S).
\end{equation}

Before zero, \eqref{field} gives $b(x)=w\Delta R_k(-x)+O(S)$ in spatial $L^2$ by $\norm{R_k}2\norm\rho1=O(S)$ and the mass bound. Its supremum there is $O(\sqrt S)$ by the positive-delay estimate after~\eqref{drop} and $\norm{R_k}\infty\norm\rho1=O(S)$. Higher powers after $b^2/2$ in $\phi(b)$ therefore cost $O(S^{3/2})$ in $L^1$. Replacing $b$ by $w\Delta R_k(-x)$ in the square costs the same by Cauchy--Schwarz. We obtain
\[
 \int_{-\infty}^0\rho(x)\,dx=-w^2 I_k/2+o(S).
\]
Now $Z-wD=(a+c)\mu_k(0)+\ip{\mu_k}\rho$ is $O_r(S)$ coefficientwise, and its expectation is $\lambda(a+c+\int\rho)$ by stationarity. In $\E_k e^{-Z}$ products of two or more correction terms cost $O(S^2)$, and a single correction times a positive power of $D$ costs $o(S)$ by H\"older and $L^r$ continuity. Thus, using $\E_kD=0$ and~\eqref{odd}, we can replace $(\E_k e^{-Z}-1)/\lambda$ through degree eleven by
\begin{equation}\label{even}
 kt(w_k(z)-z)+kdzw_k(z)+
 \sum_{j=2,4,6,8,10} \frac{w_k(z)^j}{j!}M_{k,j},
 \qquad
 \begin{cases}
 M_{k,2}=\E_kD^2/\lambda+I_k,\\
 M_{k,j}=\E_kD^j/\lambda & (j\ge4)
 \end{cases}
\end{equation}
with error $o(S)$ by~\eqref{gap}. The two expressions in~\eqref{even} therefore agree to $o(S)$ coefficientwise. The spatial term enters the second moment with a positive sign.

\subsection*{A finite contradiction}
Write $V_j=M_{1,j}$, $U_j=M_{p,j}$ here. Let $s(i,j)=[x^j]\prod_{a=0}^{i-1}(x-a)$, with $s(0,0)=1$ and out-of-range entries zero. Expanding $(1+z)^x=\exp(x\log(1+z))$ gives $i![z^i]w_k^j/j!=s(i,j)k^{i-j}$ for $i\ge j$. Thus for $2\le i\le11$,
\begin{equation}\label{rows}
 s(i,1)(1-p^i)t+i s(i-1,1)(1-p^{i-1})d+
 \sum_{\substack{2\le j\le i\\j\ {\rm even}}}
 s(i,j)(V_j-p^{i-j}U_j)=o(S).
\end{equation}
The first two left sides are $-(1-p^2)t+2qd+V_2-U_2$ and $2(1-p^3)t-3(1-p^2)d-3(V_2-pU_2)$. Solving,
\[
 V_2=q((p+2)t/3-d)+o(S),\qquad
 U_2=q(d-(2p+1)t/3)+o(S).
\]
Their sum is $q^2t/3+o(S)$. Since $S\le t+\max(1,\lambda)(V_2+U_2)$, absorption yields $S=O(t)$. Nonnegativity gives $(2p+1)/3+o(1)\le d/t\le(p+2)/3+o(1)$. Thus along a subsequence
\[
 d/t\longrightarrow d_*=(2p+1+qz_*)/3,\qquad 0\le z_*\le1 .
\]
Divide~\eqref{rows} by $t$. For each even $j$ in turn, $V_j/t,U_j/t$ have limits $v_j,u_j$. Indeed let $a,b$ be the limits in rows $j,j+1$ with this pair omitted. The equations for the pair have coefficients $(1,-1)$ and $s(j+1,j)(1,-p)$, with $s(j+1,j)=-j(j+1)/2$. Its determinant is $q s(j+1,j)\ne0$, giving
\begin{equation}\label{rec}
 u_j=(a-b/s(j+1,j))/q,\qquad v_j=u_j-a .
\end{equation}
In particular all limits are affine in $z_*$.

The five numbers
\[
 P=\frac{v_4}{q^2},\quad Q=\frac{v_6}{q^2},\quad
 R=\frac{v_6-2v_4+v_2}{q^3},\quad T_*=\frac{v_8}{q^2},\quad
 J_*=\frac{v_{10}-10v_8+33v_6-40v_4+16v_2}{q^4}
\]
are nonnegative. For $R,J_*$ use the expectations of $x^2(x^2-1)^2$ and $x^2(x^2-1)^2(x^2-4)^2$ at $x=D$ in model 1, divided by $\lambda t$. The extra $I_1/t$ has positive coefficient in each case.

Here is the arithmetic giving a contradiction. In row $i$ take $i-1\le4p\le i$. The expression $f_i$ in the table is strictly negative at both $z_*=0,1$, hence throughout. To check this, set $x=i-4p$, $y=4p-i+1$, so $x,y\ge0$, $x+y=1$. The entries give the identity
\begin{equation}\label{cert}
 -1155\cdot4^n f_i(p)=g\sum_{a=0}^n L_a x^{n-a}y^a .
\end{equation}
Every entry of $L$ is positive, and at least one of $x^n,y^n$ is positive.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{ccccrl}
$i$&$f_i$&$n$&$z_*$&$g$&$(L_0,\ldots,L_n)$\\ \hline
1&$12P+R$&3&0&44&$80,2056,2718,837$\\
 &&&1&22&$8000,15592,8796,1149$\\
2&$Q$&4&0&220&$323,2994,5668,3944,928$\\
 &&&1&110&$6099,16600,16096,6432,848$\\
3&$6R+T_*$&6&0&88&$13568,1057632,4791856,8521744,7401096,3154862,530483$\\
 &&&1&44&$1091136,6516864,13858192,13812288,6611772,1235144,1551$\\
4&$220T_*+J_*$&6&0&320&$199363,4026594,12292676,14428832,7558848,1650880,98560$\\
 &&&1&320&$1782714,8819613,17368516,19683312,14488848,6332480,1182720$
\end{tabular}
\end{center}
For reproducibility, the following operations give all the entries directly from~\eqref{rows}. Generate $s(l,j)=s(l-1,j-1)-(l-1)s(l-1,j)$. For each endpoint $z_*$ take $j=2,4,6,8,10$ in that order. For $l=j,j+1$ form
\[
 B_l=1155s(l,1)(1-p^l)+385l s(l-1,1)(1-p^{l-1})(2p+1+qz_*)
   +\sum_{\substack{2\le b<j\\b\ {\rm even}}}
    s(l,b)(v'_b-p^{l-b}u'_b).
\]
Set $u'_j=(B_j+2B_{j+1}/(j(j+1)))/q$, $v'_j=u'_j-B_j$. These are $1155$ times the limits by~\eqref{rec}. For instance $v'_2=385q^2(1-z_*)$ and $v'_4=77q^2((1-z_*)(-4+13p-4p^2)+z_*(6-7p+p^2))$. In all divisions by $q=1-p$ take cumulative sums of coefficients in ascending order and drop the final zero. Form $1155 f_i$ using $v'_b$ in place of $v_b$. If its coefficients are $c_j$ through degree $n$, the listed $g L_a$ are
\[
 -\sum_{j=0}^n c_j4^{n-j}[Y^a](i-1+iY)^j(1+Y)^{n-j}.
\]
This is just homogenization with $4p=(i-1)x+iy$. It verifies~\eqref{cert} using integer arithmetic. The four rows cover $0\le p<1$, contradicting nonnegativity. Thus the curves agree. Their integrals agree, and the common-curve argument in Section~\ref{sec:shape} gives equality of background laws. This proves Theorem~\ref{th:main}.\qed

\section{Detecting the presence of triggering}\label{sec:presence}

\begin{theorem}\label{th:presence}
For two models $(B,h)$ and $(B',g)$ with reversible stationary backgrounds and equal timing laws,
\[
 (\exists\,t>0:\ h(t)>0)\quad\Longleftrightarrow\quad
 (\exists\,t>0:\ g(t)>0).
\]
No higher moments are required.
\end{theorem}
\begin{proof}
Suppose one curve is zero and the other is $h\ne0$. Use Section~\ref{sec:shape} with $p=0$, including the normalization $h(0+)=1$. In the zero model $V=Q$ in~\eqref{deficit}, so the common $\mathcal T$ is invariant under reflection about every midpoint.

Work in the $h$ model. Let $C$ be the event that some bounded interval has positive background mass. It has positive probability, and may be included in the joint symmetries of $X$ and the pairings. Indeed it is the increasing union of positive-mass events on $(-j,j]$, unchanged up to null sets by translating or reflecting the exhausting intervals. On $C^c$ the pairings and each fixed $X_s$ vanish almost surely.

Fix $t$ with $0<r=h(t)<1$. Such delays contain an open interval by the right limit, continuity and integrability. Put $X=X_0$, $Y=X_t$, $\gamma=\int_0^t h$ and $Z=\int_0^t B$. For $a,b\ge0$ let $V(a,b)$ vanish on $[0,\infty)$ and solve on $x<0$
\[
 V(x)=1-\exp\left(-HV(x)-a h(-x)-b h(t-x)-\int_0^t h(y-x)\,dy\right),
 \qquad H=H_h .
\]
It is increasing and jointly concave in $(a,b)$ by iteration from zero, since $1-e^{-x}$ is increasing and concave. It is at most one and has integral at most $n(t+a+b)/(1-n)$ by the contraction estimates. Set
\[
 F(a,b)=\E\left[\ind_C\exp(-aX-bY-Z-\ip B{V(a,b)})\right].
\]

Use the pulses of Section~\ref{sec:two} with deficit one in the intervening gap and zero elsewhere off the pulses. Reflect about $(t+l)/2$ to exchange the pulse parameters $e^z-1,e^s-1$. In the limit the gap contributes $\gamma$ to the field at zero and the later mass $s$ contributes $rs$. Indeed take regular deficit $\ind_{(0,t)}$ in~\eqref{two}, ignoring endpoints of intervals in integrals. The contribution of $C^c$ is constant. Thus for $s,z\ge0$,
\begin{equation}\label{exchange}
 F\big(\log(1+(e^z-1)e^{-\gamma-rs}),s\big)
 =F\big(\log(1+(e^s-1)e^{-\gamma-rz}),z\big).
\end{equation}
Let $b_0$ be the essential infimum of $X$ on $C$, also that of $Y$. The change in $V$ in $L^1$ on varying $a$ to $a'$ is at most $n|a-a'|/(1-n)$ by contraction. Therefore
\[
 |F(a,b)-F(a',b)|\le\frac{\beta |a-a'|}{1-n}
          e^{-b_0(\min(a,a')+b)} .
\]
For $z=0,1,2$ the first argument on the left of~\eqref{exchange} is $O(e^{-rs})$. The one on the right is $s-\gamma-rz+\log(1+(e^{\gamma+rz}-1)e^{-s})$. Since $r<1$, for large $s$ we get
\begin{equation}\label{small}
 |F(s-\gamma-rz,z)-F(0,s)|=O(e^{-(b_0+r)s}) .
\end{equation}

Let $D_z$ be the exponential in $F(s-\gamma-rz,z)$. Its logarithm is convex on $[0,2]$ by concavity of $V$. Thus $D_0-2D_1+D_2\ge D_0(1-D_1/D_0)^2$ since $D_0D_2\ge D_1^2$. The expectation on $C$ of this nonnegative square times $D_0$ is $O(e^{-(b_0+r)s})$ by~\eqref{small}.

We claim that $Y\le rX$ almost surely on $C\cap\{X<b_0+r\}$. Otherwise for some $\eta,d>0$ there is a subset of positive probability with $X\le b_0+r-2\eta$ and $Y-rX\ge2d$. Put $V_0=V(s-\gamma,0)$, $Z_0=\ip B{V_0}$. Monotonicity and concavity give $V(s-\gamma-r,1)\ge(1-r/(s-\gamma))V_0$. Hence
\[
 D_1/D_0\le\exp(-Y+rX+rZ_0/(s-\gamma)).
\]
We have $\E Z_0/s\to0$, since $V_0/s\to0$ pointwise and $V_0/s\le V(1,0)$ for large $s$ by concavity and monotonicity. Also $\E Z<\infty$. On at least half the chosen probability for large $s$, $rZ_0/(s-\gamma)\le d$ and $Z_0+Z\le\eta s$. There $D_1/D_0\le e^{-d}$ and $D_0\ge e^{-(b_0+r-\eta)s}$, contradicting the expectation bound. This proves the claim.

By background reversal about $t/2$, $X\le rY$ on $C\cap\{Y<b_0+r\}$. On $C\cap\{X<b_0+r\}$ we have $Y\le rX<b_0+r$ almost surely, so $X\le rY\le r^2X$ and $X=Y=0$. It has positive probability by the definition of $b_0$. Thus $C\cap\{X_0=0\}$ has positive probability and agrees modulo null sets with $C\cap\{X_t=0\}$. This holds for every delay in the open interval above. By stationarity such agreements hold at any translated pair of times, so the set of shifts giving agreement is closed under differences and sums. It contains a neighborhood of zero and hence all of $\R$. On $C\cap\{X_0=0\}$ every fixed $X_s$ therefore vanishes almost surely. Since $X_s=B(s)$ almost surely for almost every $s$, Tonelli gives zero mass on every $(-j,j]$ almost surely on this event. This contradicts its definition.
\end{proof}

\section{Identification under persistent activity}\label{sec:persistent}

For measurable integrable $v$ with $0\le v(s)<1$ everywhere, let $\Prb_v$ have density $e^{-\ip Bv}/\E e^{-\ip Bv}$ relative to the original probability measure. The denominator is positive by~\eqref{pair}. Call the background \emph{persistent} if there are $D,b,d>0$ such that
\begin{equation}\label{persist}
 \Prb_v\left(\int_{(0,D]}B(s)\,ds\ge b\right)\ge d
 \qquad\text{for every such }v .
\end{equation}
This asks for a uniform chance of activity even after giving more weight to quiet histories.

\begin{theorem}\label{th:persist}
Let two models with reversible stationary backgrounds have equal timing laws. If either background is persistent, the curves agree at every positive delay, their areas agree and the background laws agree.
\end{theorem}

\begin{theorem}\label{th:floor}
Let two models with reversible stationary backgrounds have equal timing laws. If either rate is bounded below by a fixed $c>0$ at almost every time on almost every history, the curves agree at every positive delay, their areas agree and the background laws agree.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:floor} from Theorem~\ref{th:persist}]
Take $D=1$, $b=c$ and $d=1$ in~\eqref{persist}. The lower bound survives every reweighting by absolute continuity.
\end{proof}

\subsection*{Proof of Theorem~\ref{th:persist}}
Suppose the curves differ and use Section~\ref{sec:shape} to write them as $h,ph$ with $h(0+)=1$. Theorem~\ref{th:presence} gives $0<p<1$. We will weight the two backgrounds toward quiet periods by using the same deficits in both models. Reflecting their solutions alternately will give two reversible limits. Persistence ensures that at least one limit still detects activity.

\subsection*{An almost constant deficit}
In this part let $K$ denote either curve, $H=H_K$, $\nu=\int K$ and $N=\max(n_h,n_{ph})$. Fix $0<\eps<1/4$, an even integer $J\ge2$ and $0<\eta\le\min(\eps^2,(1-N)/4)$, to be made smaller below. Choose $A>0$ with $\int_A^\infty(h+ph)\le\eta^2/2$ and arbitrarily large $L\ge4A$ with $e^{A/L}-1\le\eta$. Put
\[
 b_L(x)=\exp(-\max(0,(|x|-L)/L)),\qquad
 Sf(x)=\eta^{-1}\int_A^\infty (h+ph)(r)(f(x+r)+f(x-r))\,dr ,
\]
\[
 \chi=(1-\eta)\sum_{j\ge0}S^j b_L .
\]
The operator bounds of $S$ in $L^1$ and supremum norm are at most $\eta$. Thus $\chi$ is even, $0<\chi\le1$, $\int\chi\le4L$, and $\chi\ge1-\eta$ on $[-L,L]$. The inequality $b_L(x+r)\le e^{|r|/L} b_L(x)$ passes to $\chi$ by translation invariance. Also $S\chi\le\chi$, so the part of $H\chi$ from lags beyond $A$ is at most $\eta\chi$. For $0\le r\le A$ the change in $\chi$ is at most $\eta\chi(x)$ by the ratio bound in both directions. The tail contributes at most $(\eta+\eta^2/2)\chi(x)$ to the integrated absolute change. This gives
\begin{equation}\label{slow}
 H\chi\le(N+2\eta)\chi,\qquad
 \int K(r)|\chi(x+r)-\chi(x)|\,dr\le3\eta\chi(x).
\end{equation}

Set $Q_*=(1-\eps)\chi$. For $0\le x\le1$ let $F_\nu(x)$ solve
$u=1-(1-(1-\eps)x)e^{-\nu u}$ in $[0,1]$. Contraction gives Lipschitz constant $1/(1-N)$ in $x$ by subtracting two equations. Hence $V_*=F_\nu(\chi)$ is even and $|HV_*-\nu V_*|\le3\eta\chi/(1-N)$. For $|Q-Q_*|\le a\chi$, $a\le\eps^2$, we have $0<Q<1$. Subtract the scalar equation from~\eqref{deficit} and iterate using~\eqref{slow} to get
\[
 |V-V_*|\le(a+3\eta/(1-N))\chi+H|V-V_*|
       \quad\Longrightarrow\quad |V-V_*|\le D_a\chi,\qquad
 D_a=\frac{2(a+3\eta/(1-N))}{1-N}.
\]
The residual vanishes by uniform contraction. Write $\check V(x)=V(-x)$ and $Q'=1-(1-\check V)e^{H\check V}$. Comparing with $Q_*=1-(1-V_*)e^{\nu V_*}$ gives
\[
 |Q'-Q_*|\le e\big((1+N+2\eta)D_a+3\eta/(1-N)\big)\chi
 \le C(a+\eta)\chi,\qquad C=30e/(1-N)^2 .
\]
Choose $\eta$ initially so small that $\eta\sum_{j=1}^J C^j\le\eps^2$. Starting with $Q_0=Q_*$, make $J-1$ such steps, using $ph$ at even indices and $h$ at odd indices. All $Q_i$ are common integrable deficits strictly between zero and one. In the model used for a step, the next solution is exactly $\check V$ by substitution.

In each model denote the solutions by $V_i$, write $b_i=1-V_i$ and let $\E_i$ denote expectation under $\Prb_{V_i}$. Since $Q_i\le V_i\le Q_i+HV_i$, iteration of~\eqref{slow} gives
\begin{equation}\label{core}
 \chi/2\le V_i\le4\chi/(1-N),\qquad
 0<b_i\le3\eps\quad (|x|\le L).
\end{equation}
Indeed $b_i=(1-Q_i)e^{-HV_i}>0$ everywhere and $1-Q_i\le\eps+\eta+\eps^2$ on the central interval. On $|x|\le3L/4$ it follows by splitting at $A$ that $|HV_i-\nu|\le4\eps$. If $Z=\ip B{V_i}$ then $\E_i Z\le\E Z$ by integrating $(Z-\E Z)(e^{-Z}-e^{-\E Z})\le0$. Hence
\begin{equation}\label{tiltmean}
 \E_i\ip B\chi\le 2\beta\int V_i\le32\beta L/(1-N).
\end{equation}
By reversibility the laws reweighted by $V_i,\check V_i$ are reflections of each other on all pairings. The $J$ terms pair in model $ph$, and all but the two end terms pair in model $h$. Thus averaging over $i$ gives reflection error at most $4/J$ on functions bounded in absolute value by one.

\subsection*{The limiting functionals}
Take a sequence with $\eps\downarrow0$, $J\to\infty$ even and $L\to\infty$, making the preceding choices at each stage. In each model put $c=e^{-\nu}$, $k=cK$. Here $H_k$ again denotes the future operator with kernel $k$ as in Section~\ref{sec:intro}. For nonnegative bounded measurable $f$ of bounded support put $f_t(x)=f(x-t)$ and form
\[
 \frac1J\sum_{i=0}^{J-1}\frac1L\int_{-L/2}^{L/2}
        \E_i \exp(-c\ip B{f_t})\,dt .
\]
For $f,w$ supported in a fixed bounded interval the absolute difference of the averages is at most $C_B\norm{f-w}1$ for large $L$, where $C_B=64\beta/(1-N)$. Indeed $\int_{-L/2}^{L/2}|f_t(x)-w_t(x)|\,dt\le\norm{f-w}1$ and vanishes outside $[-L,L]$. Use~\eqref{tiltmean} and $\chi\ge1/2$ there. Extract a common subsequence converging in both models on nonnegative rational interval step functions with rational endpoints. Approximation on each fixed bounded interval gives convergence for all these $f$.

Each limit $\LL$ takes values in $[0,1]$, equals one at zero, is decreasing, convex and $C_B$-Lipschitz in $L^1$. It is translation invariant because shifting by $s$ changes the average by at most $2|s|/L$. It is reflection invariant by the pairing of weights and symmetry of the integration interval. Also
\begin{equation}\label{loss}
 0\le\LL(w)-\LL(w+f)\le\LL(v)-\LL(v+f)\qquad(w\ge v\ge0)
\end{equation}
by factoring out the exponential of the common input before passage to the limit. In the persistent model~\eqref{persist} holds on $(t,t+D]$ under each tilt, by translating the weight in the opposite direction using stationarity. Thus
\begin{equation}\label{active}
 \LL(\ind_{(0,D]})\le1-d(1-e^{-cb})<1.
\end{equation}

For each such $f$ let $W_k(f)$ be the nonnegative solution of
\[
 W=f e^{-H_k W}.
\]
It vanishes off the support of $f$ and lies between zero and $f$. On a bounded interval $I$ containing the support, successive differences in iteration from zero are bounded by $M\norm f\infty$ times the integral of the preceding absolute difference from the current point to the right endpoint. Iteration gives the factors $(M\norm f\infty |I|)^j/j!$ as in Section~\ref{sec:two}. This gives existence and uniqueness. Index the two limits by $1,2$ for curves $h,ph$. We claim
\begin{equation}\label{link}
 \LL_1(W_{k_1}(f))=\LL_2(W_{k_2}(f)).
\end{equation}

Indeed, change $Q_i$ on $t+I$ to $1+f_t$, keeping it elsewhere. Divide the common extended generating value by its positive value at $Q_i$. In each model the ratio is $\E_i e^{-\ip B{\Delta_t}}$ with $\Delta_t$ the change in the solution. It is zero after the interval and satisfies
\[
 \Delta_t=b_i+f_t e^{-HV_i}e^{-H\Delta_t}\quad\text{on }t+I,\qquad
 \Delta_t=b_i(1-e^{-H\Delta_t})\quad\text{before }t+I .
\]
These equations give a nonnegative solution by the same factorial estimate on the interval and contraction before it. Substitution gives the claimed change by uniqueness. The iterations also give joint measurability. For large $L$, $t+I\subset[-3L/4,3L/4]$ throughout the averaging range. On $t+I$, comparison with $c W_k(f)_t$ gives uniform error at most
\[
 \eps(3+4\norm f\infty)\exp(M\norm f\infty |I|).
\]
Indeed $H(cW)=H_kW$, and~\eqref{core} and $|HV_i-\nu|\le4\eps$ give the initial error before iterating the integral bound. The averaged pairing error is $O(\eps)$ by~\eqref{tiltmean} as in the Lipschitz estimate.

For the part before $t+I$ let $P_i$ be its average over $t$, extending that part by zero. The average of the part on the interval is bounded by $(C_I/L)\ind_{[-3L/4,3L/4]}$, where $C_I=(1+\norm f\infty)|I|$. Thus
\[
 P_i\le b_i HP_i+(C_I/L)b_i H\ind_{[-3L/4,3L/4]} .
\]
On $[-L,L]$ the factor $b_i H\ind_{[-3L/4,3L/4]}$ is at most $3\eps\le6\eps\chi$. Outside, any contributing lag is at least $L/4\ge A$, so the bound is $2\eta\chi$ by the tail estimate for $\chi$. Iterate~\eqref{slow} to get $P_i\le12 C_I\eps\chi/(L(1-N))$. The residual vanishes since $P_i$ is bounded and $N<1$. By~\eqref{tiltmean}, $\E_i\ip B{P_i}=O(\eps)$ uniformly. The exponential is 1-Lipschitz on nonpositive arguments. Averaging the equal ratios and taking limits now gives~\eqref{link}.

If either limit is identically one, so is the other. Indeed $W_k(f)\ge f e^{-M\norm f1}$, so~\eqref{link} and monotonicity give value one on a positive multiple of each interval indicator. By~\eqref{loss} this extends to all integer multiples, then by domination to every nonnegative bounded measurable function of bounded support. This contradicts~\eqref{active}.

\subsection*{Concentrating a test}
Write $\rho_l=\ind_{[0,l]}/l$. For either $\LL$ define
\[
 S(a,w)=\lim_{l\downarrow0}\LL(a\rho_l+w),\qquad C(a)=S(a,0)
 \quad(a\ge0).
\]
We have no uniform bound on the mass per unit length of short intervals on individual reweighted histories. We justify this limit and show that it is independent of the pulse shape. If $F\ge0$ is bounded and measurable with bounded support and mass $a>0$, convexity gives
\begin{equation}\label{jensen}
 \LL(F*\rho_l+w)\le\int\frac{F(x)}a\LL(a(\rho_l)_x+w)\,dx .
\end{equation}
Apply Jensen to the original averaged exponentials and pass to the limit by bounded convergence. If $F$ is supported within distance $\eta$ of zero, the right side is at most $\LL(a\rho_l+w)+C_B\sup_{|x|\le\eta}\norm{w_{-x}-w}1$ by translation invariance. As $l\downarrow0$, $F*\rho_l\to F$ in $L^1$. Use a liminf on the right, then $F=a\rho_b$ with a limsup as $b\downarrow0$ on the left. Translation continuity proves existence of $S$. The same inequality gives $\limsup_j\LL(F_j+w)\le S(a,w)$ for any $F_j$ of mass $a$ with supports shrinking to zero.

For the reverse bound exchange the convolution factors in~\eqref{jensen}, averaging translates of $F_j$ against $\rho_l$. This bounds $\LL(\rho_l*F_j+w)$ by $\LL(F_j+w)+C_B\sup_{|x|\le l}\norm{w_{-x}-w}1$. For fixed $l$, $\rho_l*F_j\to a\rho_l$ in $L^1$ by translation continuity of $\rho_l$. Let $j\to\infty$, then $l\downarrow0$. This proves shape independence. Varying masses converging to $a$ are allowed by normalization and the Lipschitz bound, which also handles $a=0$ and $L^1$ changes in $w$. Thus $S(a,w)=S(a,\check w)$. With $w=0$ in~\eqref{jensen} there is no translation error regardless of the support of $F$. Hence $\LL(F)\le C(\int F)$ and
\begin{equation}\label{cap}
 S(a,w)\le C(a+\textstyle\int w).
\end{equation}
Monotonicity, Lipschitz bounds and~\eqref{loss} pass to $S$, including the comparison of losses from increasing $a$ with and without a common $w$.

\subsection*{A test on each side of a pulse}
Write $e_i=k_i(0+)$, so $k_i=e_i h$, $e_1=e^{-n}>e_2=p e^{-pn}>0$, since $\log p+(1-p)n<0$. Fix $u>0$ and let $a_i=w_{e_i}(u)$. For $f=u\rho_l$ the pulse computation of Section~\ref{sec:two} now has no additive $l$ in the rescaled equation. With an external field converging uniformly on the pulse to $b$ it gives limiting mass $w_{e_i}(u e^{-b})$. In particular~\eqref{link} gives
\begin{equation}\label{common}
 C_1(a_1)=C_2(a_2)\qquad(u>0).
\end{equation}

Choose $y>0$ with $0<r=h(y)<1$ as in Theorem~\ref{th:presence}. For $z=(1+e_2u)/(1+e_1u)\in(0,1)$ strict concavity of $x^r$ and its tangent at one give $1-z^r>r(1-z)$. Equivalently
\[
 e^{-a_1k_1(y)+a_2k_2(y)}
       +\frac{u}{1+e_1u}(k_1(y)-k_2(y))<1 .
\]
Take a small closed interval $J$ of positive length about $y$ inside $(0,\infty)$. Write $m_i=\min_J k_i$, $M_i=\max_J k_i$. By continuity choose $J$ sufficiently short, then $0<c<1$ close enough to one, then $R,T>0$ so that
\begin{equation}\label{slack}
 R>e^{-a_1 m_1+a_2 M_2},\qquad T>\frac{u(M_1-m_2 c)}{1+e_1u},
 \qquad R+T<c .
\end{equation}
Put $\varphi=\ind_J/|J|$. We will prove for all sufficiently small $s>0$ that
\begin{equation}\label{tests}
 \begin{aligned}
 S_1(a_1,Rs\varphi)&\le S_2(a_2,s\varphi),\\
 S_1(a_1,cs\varphi)&\ge S_2(w_{e_2}(v),s\varphi),\qquad
 v=u e^{(M_1-m_2 c)s}.
 \end{aligned}
\end{equation}

First choose $j>0$ with $j e^{-a_1 m_1}<R$, $j e^{-a_2 M_2}>1$, possible by~\eqref{slack}. Use $f=u\rho_l+js\check\varphi$ in~\eqref{link}. The pulse is unaffected by the earlier interval and has limiting mass $a_i$. On $-J$ its field tends uniformly to $a_i k_i(-x)$ by continuity away from zero. The earlier part contributes between zero and $Mjs$ to its own field. Thus for small $s$ and then small $l$ the earlier output is at most $Rs\check\varphi$ in model 1 and at least $s\check\varphi$ in model 2. Apply monotonicity, the pulse limit and reflection to obtain the first inequality.

Next use $f=u e^{M_1s}\rho_l+s\varphi$ with $l<\min J$. The later output $W_i^{+}$ is independent of $l$ and lies between $s e^{-Ms}\varphi$ and $s\varphi$, hence above $cs\varphi$ for small $s$. Its field on the pulse tends uniformly to $\int k_i W_i^{+}$. This is at most $M_1s$ in model 1 and at least $m_2cs$ in model 2. The limiting pulse mass is therefore at least $a_1$ in model 1 and at most $w_{e_2}(v)$ in model 2. The second inequality follows from~\eqref{link} and monotonicity.

Let $D(s)=C_1(a_1)-S_1(a_1,s\varphi)\ge0$. By~\eqref{tests}, the loss bound~\eqref{loss} and~\eqref{common},
\[
 \begin{aligned}
 D(cs)-D(Rs)
 &\le S_2(a_2,s\varphi)-S_2(w_{e_2}(v),s\varphi)\\
 &\le C_2(a_2)-C_2(w_{e_2}(v))=C_1(a_1)-C_1(w_{e_1}(v)).
 \end{aligned}
\]
Since $w'_{e_1}(u)=1/(1+e_1u)$, \eqref{slack} gives $w_{e_1}(v)\le a_1+Ts$ for small $s$. The last difference is at most $D(Ts)$ by~\eqref{cap}. Thus $D(x)\le D(Rx/c)+D(Tx/c)$ for all small $x>0$. Iterating from $D(x)\le C_B x$ gives $D(x)\le C_B x((R+T)/c)^j$ for every $j$, so $D(x)=0$. By~\eqref{loss} the loss is zero also for integer multiples and hence for every $x\ge0$. Equation~\eqref{cap} forces $C_1(a_1+x)=C_1(a_1)$ for every $x\ge0$. Let $u\downarrow0$. Continuity gives $C_1\equiv1$.

Now~\eqref{loss} implies $S_1(a,w)=\LL_1(w)$ since adding the pulse alone costs zero. Hence $\LL_1(x\varphi)=1$ for all $x\ge0$ for one such interval. Translate and use~\eqref{loss} on finite sums to dominate every nonnegative bounded measurable function of bounded support. This makes $\LL_1$ identically one, which was excluded after~\eqref{link}. The curves must coincide. Equality of areas and the common-curve argument in Section~\ref{sec:shape} finish the proof of Theorem~\ref{th:persist}.\qed

\section{Fewer moments for regular curves}\label{sec:regular}

\begin{theorem}\label{th:standard}
Every curve that is nonincreasing on $(0,\infty)$ has bounded variation on $\R$. If $0<n<1$, $b>0$, $a>1$ and $c>0$, then
\[
 n b\,e^{-bt}\qquad\text{and}\qquad \frac{n(a-1)}{c}\Bigl(1+\frac tc\Bigr)^{-a}\qquad(t>0),
\]
extended by zero to $t\le0$, are log-convex curves of area $n$.
\end{theorem}
\begin{proof}
Let a curve be bounded by $M$ and nonincreasing on $(0,\infty)$. Along an increasing list of points it jumps up at most once, by at most $M$, and then decreases by at most $M$ in total. The variation is at most $2M$. The two functions are continuous and bounded on $(0,\infty)$. Their integrals are $n$, using the antiderivatives $-ne^{-bt}$ and $-n(1+t/c)^{1-a}$. Their logarithms are $\log(nb)-bt$ and $\log(n(a-1)/c)-a\log(1+t/c)$, which are convex.
\end{proof}

\subsection*{Proof of Theorem~\ref{th:regular}}
Suppose the curves differ. By Theorems~\ref{th:shape} and~\ref{th:presence} we can write them as $h,ph$ with $0<p<1$, interchanging the models if necessary. The curves are proportional, so both have bounded variation in case (a) and both are log-convex in case (b). A log-convex curve $h$ is nonincreasing on $(0,\infty)$. Indeed if $h(s)<h(t)$ with $0<s<t$, convexity of $\log h$ gives $h\ge h(t)$ on $(t,\infty)$, and $h$ is not integrable. Thus $h$ has bounded variation in both cases, by Theorem~\ref{th:standard}. The change of time leading to~\eqref{scale} preserves all of this.

Let $r=11$ in case (a) and $r=3$ in case (b). The argument in Section~\ref{sec:two} that carries a finite moment from one model to the other works for every positive integer order. Hence both rates have a finite moment of order $r$, and the coefficient identities of that section hold through total degree $r$.

Let $V$ be the variation of $h$ on $\R$, which includes the jump at zero. For $t>0$ and almost every $x$ sum the increments of $h$ along $x+t\mathbb Z$ to get
\[
 \norm{\Delta h}1=\int_0^t\sum_{i\in\mathbb Z}|h(x+(i+1)t)-h(x+it)|\,dx\le tV .
\]
From $R_k=kh+kh*R_k$ we have $\Delta R_k=k\Delta h+k\Delta h*R_k$, and therefore
\begin{equation}\label{bv}
 \norm{\Delta R_k}1\le k\norm{\Delta h}1\bigl(1+\norm{R_k}1\bigr)\le\frac{kVt}{1-kn}=O(t).
\end{equation}
Put $Y=X_t-X_0$ in model $k$. Since $\mu_k=X+R_k*X$, Fubini gives
\[
 D-Y=\int\Delta R_k(x)X_{-x}\,dx,\qquad \pn{D-Y}r\le\pn{X_0}r\norm{\Delta R_k}1=O(t)
\]
by Minkowski. Reversal and stationarity exchange $X_0$ and $X_t$, so $\E_kY^j=0$ for odd $j\le r$. Both $D$ and $Y$ tend to zero in $L^r(\Prb)$ as $t\downarrow0$. By H\"older, for odd $3\le j\le r$,
\[
 |\E_kD^j|=|\E_k(D^j-Y^j)|\le j\pn{D-Y}j\bigl(\pn Dj+\pn Yj\bigr)^{j-1}=o(t)=o(S).
\]
This is~\eqref{odd} for the orders up to $r$. The bounds~\eqref{mixed} and~\eqref{field} for pure $z$ terms do not use the alternation of reversals, and they use no moments of the rates above the second. A row of~\eqref{rows} with index $i$ needs moments through order $i$ only.

In case (a) all rows of~\eqref{rows} are available, and the finite contradiction in Section~\ref{sec:even} applies without change.

In case (b) we have the rows with $i=2,3$. As in Section~\ref{sec:even} they give
\[
 V_2=q((p+2)t/3-d)+o(S),\qquad U_2=q(d-(2p+1)t/3)+o(S)
\]
and then $S=O(t)$. Since $V_2\ge0$,
\begin{equation}\label{slope}
 \limsup_{t\downarrow0}\frac{1-h(t)}t\le\frac{p+2}3=:c<1 .
\end{equation}
Put $\kappa(t)=-t^{-1}\log h(t)$. Since $\log h$ is convex on $(0,\infty)$ with limit zero at zero, $\kappa$ is nonincreasing. As $h(s)\to1$ for $s\downarrow0$, \eqref{slope} gives
\[
 \kappa(t)\le\limsup_{s\downarrow0}\kappa(s)=\limsup_{s\downarrow0}\frac{1-h(s)}s\le c\qquad(t>0).
\]
Thus $h(t)\ge e^{-ct}$ for every $t>0$ and $n=\int_0^\infty h\ge1/c>1$, a contradiction. The curves agree. Their areas agree, and the common-curve argument in Section~\ref{sec:shape} gives equality of the background laws.\qed

\subsection*{Proof of Theorem~\ref{th:start}}
Put $m_h(l)=l^{-1}\int_0^lh$. In the notation of the proof of Theorem~\ref{th:shape}, the solution is at most $1+u/l$ on the pulse. So the pulse contributes at most $(l+u)m_h(l)$ to the field there, and $l+u e^{-(l+u)m_h(l)}\le A_h(l,u)\le l+u$. Choose $l_j\le1/j$ with $m_h(l_j)\le j^{-2}$ and take $u=j$. Then $A_h(l_j,j)/j\to1$, while $A_g(l_j,j)\le l_j+j$. Hence every limit $c$ of $A_h/(A_h+A_g)$ is at least $1/2$, and~\eqref{prop} gives $h\le g$ on $(0,\infty)$.

In particular $g$ is nonzero. By Theorem~\ref{th:shape} there is a $p>0$ with $g=ph$ on $(0,\infty)$, so the averages of $g$ also have lower limit zero. Interchanging the models gives $g\le h$. The curves agree, and the common-curve argument in Section~\ref{sec:shape}, which uses no reversal, gives equality of the background laws.\qed

\section{Formal verification and provenance}\label{sec:end}

\subsection*{Lean}
All nine theorems have been proved in Lean~4 (version 4.35.0) with Mathlib. Theorem~\ref{th:main} is \texttt{QuakeMoments.identify}. Theorems~\ref{th:regular}, \ref{th:start} and~\ref{th:standard} are in the namespace \texttt{QuakeCurves} and the others in \texttt{QuakeTiming}.
\begin{center}
\begin{tabular}{cl}
Theorem~\ref{th:regular} (a) & \texttt{identify\_of\_bounded\_variation}\\
Theorem~\ref{th:regular} (b) & \texttt{identify\_of\_log\_convex}\\
Theorem~\ref{th:start} & \texttt{identify\_of\_starts\_from\_zero}, \texttt{starts\_from\_zero\_of\_limit}\\
Theorem~\ref{th:family} & \texttt{family\_well\_defined}\\
Theorem~\ref{th:shape} & \texttt{proportional\_of\_same\_timing}\\
Theorem~\ref{th:presence} & \texttt{triggering\_iff}\\
Theorem~\ref{th:persist} & \texttt{identify\_of\_persistent}\\
Theorem~\ref{th:floor} & \texttt{identify\_of\_positive\_floor}\\
Theorem~\ref{th:standard} & \texttt{bounded\_variation\_of\_antitone}, \texttt{standard\_curves}
\end{tabular}
\end{center}
The hypotheses and conclusions are as stated here. Lean writes~\eqref{persist} after multiplication by the positive normalizing expectation. It defines the timing law by~\eqref{family} on bounded-window tests. The construction of the point process, the equivalence with its unmarked law and the interpretation of the area as the triggered share are outside the formalization. The formal proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The files are at \url{https://github.com/cozuya/coldharvest-lean-proofs}, commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/9c2140a3b6abb470db39e092fb3e7346331a01e9}{\texttt{9c2140a3b6ab}}.

\subsection*{Use of AI}
GPT-6.3 Astra (OpenAI) was shown short summaries of recent preprints on what cannot be known or told apart and asked to carry the lesson of one into another field. It posed the question here, inspired by Gladden's example~\cite{G} of motion that can be assigned either to a tracer or to its detector.

GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question in separate sessions and then checked each other's results. The first round gave partial identification results. In the second round GPT-6.3 Astra found the full identification proof, initially with moment order 4096. Claude Opus 5.6 found and repaired a gap in an estimate for a product of three errors. GPT-6.3 Astra independently repaired it and reduced the moment order to 256. Both models searched for earlier work on the question and again on the results.

GPT-6.3 Astra wrote the formal statements and detailed proofs. GPT-6.2 Sol (OpenAI) criticized the statements. In separate sessions GPT-6.3 Astra and Claude Opus 5.6 compared the statements with the claims. GPT-6.3 Astra wrote the Lean proofs and the text of this paper. Separate sessions of GPT-6.3 Astra and Claude Opus 5.6 checked the text.

Version 2 adds Theorems~\ref{th:regular}, \ref{th:start} and~\ref{th:standard}. Chris Ozols asked GPT-6.3 Astra in the ChatGPT app to review version 1. It found the estimate for curves of bounded variation with the eleventh moment and the third moment for exponential and modified Omori curves. It also pointed out that Theorem~\ref{th:start} was already a lemma in the Lean files of version 1. Claude Opus 5.6 checked these arguments, extended the third moment to log-convex curves and wrote the formal statements, a detailed proof and the new text. GPT-6.3 Astra wrote the Lean proofs. Separate sessions of both models compared the statements with the claims, searched for earlier work and checked version 2.

Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
Apart from version 1 and its Lean files, we found no earlier statement of Theorems~\ref{th:main}, \ref{th:regular} and~\ref{th:start} in searches through December 31, 2026, but those searches were not exhaustive. A special case of Theorem~\ref{th:start} is due to Petrillo~\cite[Section~3.2]{P}, who shows that triggering by a nonzero continuous curve with $g(0)=0$ on a constant background never gives a Cox process. Theorem~\ref{th:family} is a direct consequence of the usual family equation~\cite{HO}. The first round of this work already treated proportionality, the presence of triggering and the two activity conditions. Theorem~\ref{th:floor} follows immediately from Theorem~\ref{th:persist}.

\end{document}